\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{184953}
\hypersetup{colorlinks=true,allcolors=ink,pdftitle={Comparing two-sided context filters by replacement graphs},pdfauthor={PeiFeng Zeng}}
\newcommand{\R}{\mathcal R}
\newcommand{\N}{\mathbb N}

\newcommand{\pr}{\operatorname{pr}}
\newcommand{\prof}{\operatorname{Prof}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Comparing two-sided context filters\\[4pt]by replacement graphs\par}
\medskip{\large PeiFeng Zeng\par}
\smallskip{\small Hunan University of Technology, Zhuzhou, Hunan, China\\
\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}\quad
28 December 2026\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}
\begin{abstract}
Two elements of a monoid are equivalent for a language if they give the same membership answer on a filter-large set of two-sided contexts. We characterize inclusion between the resulting finite-index language classes for divisible filters on finitely generated monoids. The proof uses replacement graphs and a uniformity theorem: if every binary observation of a labelling has finite index, one finite-index congruence works for all observations. For principal filters, one sequence of relations tests every pair of context sets by graph connectivity. When the allowed prefixes and suffixes are chosen independently in a free monoid, inclusion reduces to two uniform length bounds. This gives a decision procedure for regular context ideals. We also prove a finite-row regularity criterion and give counterexamples concerning common agreement sets and divisibility of slices.
\end{abstract}
\section{Agreement in two-sided contexts}
The syntactic congruence of a language tests all left and right contexts.
Which changes to the set of tests preserve the class of languages of finite
index? This is the two-sided question raised by Guo and Wang
\cite[Question~5, p.~62]{gw}. See Prodinger~\cite{prod} and the companion
preprint~\cite{one} for the one-sided setting, and Guo, Wang and
Shum~\cite[Sections~4--5]{survey} for terminology and related problems.

Let $M$ be a monoid, $1$ its identity and $T\subseteq M$ a language with
indicator $t$. For an ordinary filter $L$ on $M^2$, put
\[
 F_T(x,y)=\{(u,v):t(uxv)=t(uyv)\},\qquad
 x\sim_{L,T}y\iff F_T(x,y)\in L.
\]
We allow the improper filter. Write $\R_L$ for the class of $T$ such that
$\sim_{L,T}$ has finite index. This is an equivalence relation by finite
intersection and upward closure. Say that $L$ is \emph{divisible} if it is
closed under inverse images by $(u,v)\mapsto(ua,bv)$ for all $a,b\in M$.
Then $\sim_{L,T}$ is a congruence: the inverse image of $F_T(x,y)$ is
$F_T(axb,ayb)$.

Throughout Sections~2--6 fix a finite generating map $g:X\to M$ (that is,
$X$ is finite and its image generates $M$). Write $a$ for $g(a)$ in
products. The comparison theorem concerns ordinary filters, not arbitrary
semifilters. Our tests are structural; the graphs need not be finite.

\newpage
\section{A uniform finite quotient}
Let $K$ be divisible and let $c:M\to D$ be any labelling. A \emph{cut}
$B\subseteq D$ gives the binary observation $T_B=c^{-1}(B)$. For
$x\in M$ put $c_x(u,v)=c(uxv)$. Its profile is the function
\[
  \prof_K(c,x):p\longmapsto(c_x)_*p,\qquad
  p\text{ an ultrafilter on }M^2\text{ containing }K,
\]
where $B\in f_*p$ means $f^{-1}(B)\in p$. We have
\begin{equation}\label{eq:cut}
 \prof_K(c,x)=\prof_K(c,y)
 \quad\Longleftrightarrow\quad
 x\sim_{K,T_B}y\quad\text{for all }B\subseteq D.
\end{equation}
Indeed, in an ultrafilter the agreement set of two predicates belongs to the
ultrafilter precisely when their truth sets either both belong to it or both
do not. A set belongs to $K$ precisely when every extending ultrafilter
contains it: otherwise one can adjoin its complement and extend to an
ultrafilter. For the improper filter both sides of~\eqref{eq:cut} hold
vacuously or by definition.

\begin{lemma}[Separation]\label{lem:sep}
If $P_n,Q_n$ are ultrafilters on $D$ with $P_n\ne Q_n$ for every $n\in\N$,
there exists $B\subseteq D$ belonging to exactly one of $P_n,Q_n$ for
arbitrarily large $n$.
\end{lemma}
\begin{proof}
Suppose the families $\mathcal H_i=\{B:(B\in P_n\iff B\in Q_n)\text{ for all }n\ge i\}$
cover $\mathcal P(D)$. Take a free ultrafilter $U$ on $\N$ and define an
ultrafilter $r$ by $A\in r$ if $\{n:A\in P_n\}\in U$. Call two ultrafilters
$i$-equivalent when they agree on $\mathcal H_i$.

Given $S\in r$, we can find distinct $i$-equivalent ultrafilters $p,q$
containing $S$, both different from $r$. Indeed, take a sufficiently late
pair $P_n,Q_n$ containing $S$ on both sides, using $S\in\mathcal H_j$ for
some $j$. Orient it so that $p\ne r$. If $q=r$, choose $V\in r$ with
$V\notin p$ and repeat inside $S\cap V$. If this second pair meets $r$ too,
its other endpoint is different from $p$ and is $i$-equivalent to $p$ via $r$.

Starting with $S_0=D$, choose such $p_i,q_i$ for $S_i$ and $i$. Intersect
$S_i$ with two members of $r$, one excluded by $p_i$ and one by $q_i$, to
obtain $S_{i+1}\in r$. Then $E_i=S_i\setminus S_{i+1}$ belongs to both
$p_i$ and $q_i$. Choose $V_i\in p_i\setminus q_i$. The layers $E_i$ are
disjoint, so $B=\bigcup_i(E_i\cap V_i)$ agrees with $V_i$ on $E_i$.
It separates $p_i,q_i$ for every $i$, hence belongs to no $\mathcal H_i$.
\end{proof}

This lemma is also a consequence of the classical Grothendieck property of
$\ell_\infty(D)=C(\beta D)$; compare \cite[Corollary~6.6]{ksz}. Failure of
the lemma would make $(\delta_{P_n}-\delta_{Q_n})/2$ weak-star null, first
on clopen indicators and then by density on all continuous functions. These
measures have norm one and finite support, contradicting that corollary.

\newpage
\begin{lemma}[Universal finite tests]\label{lem:approx}
There are finite-index equivalences $\theta_n$ on $M$ such that every
finite-index equivalence stable under left multiplication contains all
sufficiently late $\theta_n$.
\end{lemma}
\begin{proof}
For every $k\le n$ consider every table of maps $d_a:[k]\to[k]$, $a\in X$,
where $[k]=\{0,\ldots,k-1\}$. Keep every run $f:M\to[k]$ satisfying
$f(aw)=d_a(f(w))$. For each table at most $k$ runs exist: $f(1)$ determines
all values by generation. Define $x\mathrel{\theta_n}y$ by equality in all
these runs. This uses finitely many finite coordinates. If $R$ is a left-stable
equivalence of index $k$, numbering its classes makes its quotient map one
such run whenever $n\ge k$.
\end{proof}

\begin{theorem}[Uniformity]\label{thm:uniform}
All cuts $T_B$ belong to $\R_K$ if and only if $x\mapsto\prof_K(c,x)$ has
finite image. Equivalently, a single finite-index congruence refines all the
cut congruences.
\end{theorem}
\begin{proof}
The reverse implication follows from~\eqref{eq:cut}. Conversely, assume
all cuts have finite index but there are infinitely many profiles. For each
$n$, choose $x_n\mathrel{\theta_n}y_n$ with different profiles; otherwise
there would be at most $[M:\theta_n]$ profiles. Choose an extending
ultrafilter $p_n$ at which the two profiles differ. By Lemma~\ref{lem:sep}
one cut $B$ separates $(c_{x_n})_*p_n$ and $(c_{y_n})_*p_n$ for arbitrarily
large $n$. For those $n$ we have $F_{T_B}(x_n,y_n)\notin K$. But
Lemma~\ref{lem:approx} gives $\theta_n\subseteq{\sim_{K,T_B}}$ eventually,
a contradiction. By~\eqref{eq:cut} the profile kernel is an intersection
of congruences, so it is itself a congruence.
\end{proof}

\section{Replacement graphs and comparison}\label{sec:graphs}
An $L$-table consists of a finite $S\subseteq M$ with $1\in S$, a map
$\delta:S\times X\to S$, and one $A\in L$. Give $M$ the undirected edges
\begin{equation}\label{eq:graph}
    urav\ \longleftrightarrow\ u\delta(r,a)v
    \qquad(r\in S,\ a\in X,\ (u,v)\in A).
\end{equation}
Write $c$ for the map sending each vertex to its connected component.
\begin{lemma}\label{lem:graph}
For divisible $L$, a language belongs to $\R_L$ exactly when it is a union
of components of the graph of some $L$-table.
\end{lemma}
\begin{proof}
Take representatives for $\sim_{L,T}$, adjoin $1$, and choose $\delta(r,a)$
equivalent to $ra$. Intersect the finitely many $F_T(ra,\delta(r,a))$ to
obtain $A$. Each edge preserves membership. Conversely a union of components
satisfies $ra\sim_{L,T}\delta(r,a)$ because $A$ is large. Starting at $1$
and using right compatibility after each letter gives a representative in
$S$ for every word in the generators.
\end{proof}

\newpage
\begin{theorem}[Comparison]\label{thm:main}
For ordinary divisible filters $L,K$ on $M^2$, one has $\R_L\subseteq\R_K$
if and only if, for every $L$-table, the component map $c$ in~\eqref{eq:graph}
has only finitely many $K$-profiles. Equality is equivalent to this test
in both directions.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:graph}, inclusion is exactly the assertion that for each
source graph all cuts of its component map belong to $\R_K$. Apply
Theorem~\ref{thm:uniform} separately to each graph.
\end{proof}

\section{One sequence for all principal filters}\label{sec:chain}
For $\Omega\subseteq M^2$ write $\pr(\Omega)=\{A:\Omega\subseteq A\}$ and
$\R_\Omega=\R_{\pr(\Omega)}$ here and in the next section. Divisibility means that
$(u,v)\in\Omega$ implies $(ua,bv)\in\Omega$ for all $a,b$. Profile equality
for $\pr(\Omega)$ is simply equality of the tables $(c(uxv))_{(u,v)\in\Omega}$:
use singleton cuts in~\eqref{eq:cut}. In particular, a principal target in
Theorem~\ref{thm:main} needs no ultrafilters in its test.

For any equivalence $R$ on $M$ let $E_\Omega(R)$ be the equivalence generated
by the pairs $(uxv,uyv)$ with $(u,v)\in\Omega$ and $x\mathrel R y$.
It is connectivity in an undirected graph; outside the edges, vertices
are singletons. Use the same $\theta_n$ from Lemma~\ref{lem:approx} for all
context sets.
\begin{theorem}\label{thm:chain}
For all $\Omega,\Psi$ with divisible principal filters,
\[
 \R_\Omega\subseteq\R_\Psi\quad\Longleftrightarrow\quad
 \forall n\ \exists m\quad E_\Psi(\theta_m)\subseteq E_\Omega(\theta_n).
\]
\end{theorem}
\begin{proof}
Fix $n$ and label vertices by their $E_\Omega(\theta_n)$-classes. Every cut
has $\Omega$-congruence containing $\theta_n$. By inclusion and uniformity,
there are finitely many $\Psi$-tables of labels. Their equality is a
congruence by~\eqref{eq:cut}, so it contains some $\theta_m$. Each generating
edge of $E_\Psi(\theta_m)$ thus lies in $E_\Omega(\theta_n)$, as required.

Conversely, if $T\in\R_\Omega$, its $\Omega$-congruence contains some
$\theta_n$. Thus $T$ is constant on $E_\Omega(\theta_n)$-classes and hence
on $E_\Psi(\theta_m)$-classes for the asserted $m$. Its $\Psi$-congruence
contains $\theta_m$, proving finite index.
\end{proof}

For $M=X^*$ and any set $\Delta$ of prefix-suffix pairs take
$\Omega_\Delta=\{(su,vt):(s,t)\in\Delta,\ u,v\in M\}$. These sets satisfy
the closure condition. Applying the theorem in both directions gives a
connectivity criterion for \cite[Problem~5.7]{survey}, including infinite
sets. Unlike the finite-case criterion in \cite[Proposition~5.5]{survey},
it need not be a finite test. See also \cite{ps,book}; we have not compared
those later texts in full and make no claim of priority.

\newpage
\section{Independent prefixes and suffixes}\label{sec:ideals}
Let $M=X^*$ with $X$ finite. Write $X^{\ge n}$ for the words of length at
least $n$. For $k\ge0$, define
\[
 D_k(\Omega)=\{uzv:(u,v)\in\Omega,\ |z|>k\}.
\]
\begin{lemma}\label{lem:core}
Suppose $\pr(\Psi)$ is divisible and $\R_\Omega\subseteq\R_\Psi$. For each
$k$ there is $n$ such that $pxq\in D_k(\Omega)$ whenever $(p,q)\in\Psi$
and $|x|\ge n$.
\end{lemma}
\begin{proof}
Give all words in $D_k(\Omega)$ one label and every remaining word its own
distinct label. Every cut belongs to $\R_\Omega$: all middle words longer
than $k$ agree and only finitely many words have length at most $k$.
By inclusion and Theorem~\ref{thm:uniform}, only finitely many
$\Psi$-tables of labels occur. Take $n$ larger than the lengths of one
representative per table. For $|x|\ge n$ its representative $y$ has
$|y|<|x|$. Then $pxq$ and $pyq$ have equal labels but different lengths,
so both have the shared label.
\end{proof}

\begin{theorem}[Product contexts]\label{thm:product}
Let $U,P$ be right ideals and $V,Q$ left ideals of $M$, with $P,Q$ nonempty.
Then
\[
 \R_{U\times V}\subseteq\R_{P\times Q}\quad\Longleftrightarrow\quad
 \exists n,m\ge0:\quad P X^{\ge n}\subseteq U,\qquad X^{\ge m}Q\subseteq V.
\]
\end{theorem}
\begin{proof}
Fix $q\in Q$ and apply Lemma~\ref{lem:core} with $k=|q|$. For $p\in P$ and
$|x|\ge n$, write $pxq=uzv$ with $u\in U$, $v\in V$, $|z|>|q|$. Then $u$
is a prefix of $px$, so $px\in U$. Fixing $p\in P$ instead gives the other
bound by symmetry.

Conversely, the following works for any $\Omega,\Psi$ such that
$(pa,bq)\in\Omega$ whenever $(p,q)\in\Psi$, $|a|=n$ and $|b|=m$. For
$T\in\R_\Omega$, write each word of length at least $n+m$ as $azb$ with
these end lengths. Replace $z$ by a representative of its $\Omega$-class.
This preserves every $\Psi$-test since $pazbq=(pa)z(bq)$. There are only
finitely many results and finitely many shorter words. The stated bounds
give exactly the required absorption for the product contexts.
\end{proof}

\textbf{A finite test.} Given finite automata for all four ideals, use a
complete deterministic automaton for $U$. Mark its states reached by words
in $P$ using a product with an automaton for $P$. The first bound fails
exactly when a cycle of rejecting states is reachable from a marked state:
acceptance is permanent by right closure, and a long rejecting run repeats
a state. Otherwise the state count is a valid bound. Reverse words for the
second test.

\textbf{Example.} Over $X=\{a,b\}$, take $P=b^*aM$ and $V=Q=M$. Replacing
$P$ by $U=b^*aXM$ removes the infinite set $b^*a$ but preserves the class
($n=1$ and $U\subseteq P$). Replacing it by the words with at least two
occurrences of $a$ strictly enlarges the class: $ab^j$ defeats every bound.

\newpage
\section{When all cuts can share one large set}
The finite quotient of Theorem~\ref{thm:uniform} is independent of the cut.
The witnessing large set for a fixed pair may still depend on that cut.
The distinction matters even for words over one letter.

\begin{lemma}\label{lem:base}
If a filter $F$ on $I$ has a countable base and $f,h:I\to D$, then
\[
 \bigl(\forall B\subseteq D,\ \{i:f(i)\in B\iff h(i)\in B\}\in F\bigr)
 \quad\Longleftrightarrow\quad \{i:f(i)=h(i)\}\in F.
\]
\end{lemma}
\begin{proof}
Choose a decreasing base $A_n$ by taking finite intersections. If no $A_n$
is contained in the equality set, pick $i_n\in A_n$ where $f,h$ differ.
Apply Lemma~\ref{lem:sep} to the principal ultrafilters at $f(i_n),h(i_n)$.
The resulting cut separates values at arbitrarily large $n$, although its
agreement set contains some $A_N$. The converse is upward closure.
\end{proof}

\begin{corollary}\label{cor:direct}
If $K$ has a countable base in Theorem~\ref{thm:main}, the test on each
component map $c$ is equivalent to the existence of a finite $S_c\subseteq M$
such that for every $x$ some $y\in S_c$ satisfies
$\{(u,v):c(uxv)=c(uyv)\}\in K$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:base} to $c_x,c_y$ in~\eqref{eq:cut} and take one
representative of each profile.
\end{proof}

\begin{theorem}\label{thm:sharp}
On every nonempty alphabet $X$ there is a proper divisible filter $K$ on
$(X^*)^2$ and a labelling $c:X^*\to\N$ such that every cut has index one,
but for $|x|\ne|y|$ the set $\{(u,v):c(uxv)\ne c(uyv)\}$ belongs to $K$.
\end{theorem}
\begin{proof}
Concatenate an enumeration of all finite strings of natural numbers to get a
sequence $d$ containing every finite block. Put $c(w)=d(|w|)$. For a finite
family $\mathcal B$ of subsets of $\N$ and $n\in\N$, take the set of
contexts with $k=|u|+|v|$ for which
\[
 d(k),\ d(k+1),\ \ldots,\ d(k+n)
\]
are pairwise distinct and have identical membership in every $B\in\mathcal B$.
This set is nonempty: some joint colour class is infinite, so $n+1$ distinct
members form a block of $d$, and every $k$ is realizable. Uniting the families
and taking the larger bound refines two such sets. They form a proper filter
base. A shift by total length $r$ is handled by taking the bound $r+n$ and
restricting to its last $n+1$ entries, proving divisibility. Now use
$n=\max(|x|,|y|)$, with family $\{B\}$ for cut agreement and the empty family
for disagreement at unequal lengths.
\end{proof}

Thus $K$ cannot have a countable base. This example concerns arbitrary
labellings; it does not assert that the labelling is the component map of
a source table, or disprove Corollary~\ref{cor:direct} for such maps without
the countability hypothesis.

\newpage
\section{A finite-row regularity criterion}
Say $T$ is regular if its residuals $D_uT:v\mapsto t(uv)$ take only finitely
many values as $u$ varies. Let $L$ now be any family of subsets of $M^2$.
A finite $L$-cover of $T$ is a finite $S\subseteq M$ such that for each $x$
there is $y\in S$ with $F_T(x,y)\in L$. When the relation is an equivalence,
this is exactly finite index.

A relation $A\subseteq M^2$ has \emph{finite rows} if the sets
$A_u=\{v:(u,v)\in A\}$ take finitely many distinct values. Equivalently,
$A$ is a finite union of rectangles with arbitrary sides. In one direction
record membership of $u$ in the left sides. In the other, group all $u$ with
the same row and take the product of each group with that row.

\begin{theorem}\label{thm:rows}
Let $M$ be finitely generated. If $M^2\in L$ and every member of $L$ has
finite rows, then $T$ has a finite $L$-cover if and only if $T$ is regular.
\end{theorem}
\begin{proof}
If $T$ is regular, each $x$ acts on the finite residual set by
$D_uT\mapsto D_{ux}T$. This is well defined by evaluation at $xv$.
Equal actions imply agreement in every context, so a representative for
each action suffices.

Conversely adjoin $1$ to a finite cover $S$, and choose $\delta(r,a)\in S$
with $A_{r,a}=F_T(ra,\delta(r,a))\in L$ for each $r\in S$ and generator $a$.
Encode $u$ by the finite-valued data
\[
 C(u)=\big((t(ur))_{r\in S},\ ((A_{r,a})_u)_{r\in S,a\in X}\big).
\]
If $C(u)=C(z)$ then $t(urw)=t(zrw)$ for all $r\in S$ and all $w$, by
induction on a word representing $w$. The empty word uses the first data.
For $w=av$, the second data say that the equalities
\[
 t(urav)=t(u\delta(r,a)v),\qquad t(zrav)=t(z\delta(r,a)v)
\]
have the same truth value. Their right sides agree by induction. Since the
values are binary the left sides agree too. Take $r=1$. With $m_{r,a}$
distinct rows for $A_{r,a}$, this bounds the residual count by
$2^{|S|}\prod_{r,a}m_{r,a}$.
\end{proof}

If $A$ contains $(M\setminus F)\times(M\setminus G)$ for finite $F,G$, it
has at most $|F|+2^{|G|}$ rows. This includes cofinite $A$, giving the
cofinite-index criterion even on noncancellative finitely generated monoids;
compatibility with multiplication is not needed. The finite-alphabet free
case is already in \cite[Theorem~4.5]{survey}.

\begin{example}\label{ex:infinite}
On $\N^*$ let $T=\{aa:a\in\N\}$. The residuals $D_aT=\{a\}$ are distinct.
For nonempty $x$ beginning in $a$, accepting contexts lie among
$(1,1),(a,1),(1,a)$. Thus any two nonempty words agree cofinitely. The
empty word is accepted in all contexts $(a,a)$, unlike every nonempty word.
The cofinite index is exactly two.
\end{example}

\newpage
\section{Divisibility cannot be tested by slices}
A semifilter contains the full set and is closed under the operation
$A*B=\{p:p\in A\iff p\in B\}$. Every ordinary filter is a semifilter.
For each fixed $u$, the row family consists of the rows $A_u$ as $A$
ranges over the family; columns are defined symmetrically.

\begin{proposition}\label{prop:slice}
The answer to \cite[Problem~4.6]{survey} is negative even for proper ordinary
filters whose row and column families are all proper and divisible on both sides.
\end{proposition}
\begin{proof}
Let $M=\{a,b\}^*$, $J=MaM$ and $C=(J\times M)\cup(M\times J)$. Take
\[
 L=\{A\supseteq C:\ \exists N\ \forall n\ge N,\ (b^n,b^n)\in A\}.
\]
This is a proper filter by taking the maximum of two thresholds and using
$C\ne\varnothing$. At $u$, the row family is precisely $\pr(C_u)$: placing
any superset of $C_u$ in that row and filling all others loses at most one
diagonal point. Columns are symmetric. Each base is $M$ or the two-sided
ideal $J$, so the slices are proper and divisible. Yet $C$ together with the
full diagonal belongs to $L$, and either inner shift by $b$ removes every
$(b^n,b^n)$ from its inverse image. Neither shift preserves $L$.
\end{proof}

\section*{Verification and provenance}
The \href{https://github.com/AmiyaRabbit123/context-filters-lean/tree/5a94c904898634ff454f29b8e37df9782fef650d}{Lean 4.36.0 project (commit \code{5a94c90})}
uses Mathlib v4.36.0 and is licensed separately under Apache-2.0.
The 17 targets in \code{Challenge.lean} are intentionally unproved there;
\code{Solution.lean} contains their proofs. They include uniformity,
comparison, the universal sequence, long middle factors, absorption, the
product criterion, the countable-base criterion and its counterexample,
finite rows, the cofinite case, the infinite alphabet obstruction and the
slice result. The prefix-suffix application, automaton test and example,
numerical bounds, exact index two and literature comparisons are prose
deductions. The solution uses no placeholder proofs.

PeiFeng Zeng supplied the collection and requested problem selection, proof
search and verification. OpenAI Codex agents selected the problems, developed
the arguments, wrote the Lean proofs, searched for references and drafted the
text. This manuscript is primarily AI-generated. No part has been checked
and understood by a human. Machine verification does not establish priority.

\end{document}